\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{microtype}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The asymptotic expansion of the Kashaev invariant of the twist knots K\_p for p <= -3 and p = 4, 5},
  pdfauthor={Guilherme Ferreira da Silva}
}

\makeatletter
\renewcommand*{\@seccntformat}[1]{\csname the#1\endcsname\csname secdot@#1\endcsname\quad}
\newcommand*{\secdot@section}{.}
\makeatother

\newcommand{\runin}[1]{\par\addvspace{\smallskipamount}\noindent\textit{#1}\space\ignorespaces}

\newenvironment{alphlist}{\begin{enumerate}}{\end{enumerate}}
\newenvironment{parenlist}{\begin{enumerate}}{\end{enumerate}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\zR}{\zeta_{\mathrm{R}}}
\newcommand{\DomH}{D_{\mathrm{H}}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\clamp}{clamp}

\theoremstyle{plain}
\newtheorem*{thmOne}{Theorem 1}
\newtheorem*{corTwo}{Corollary 2}
\newtheorem*{corThree}{Corollary 3}
\newtheorem*{propA}{Proposition A}
\newtheorem*{propB}{Proposition B}
\newtheorem*{propC}{Proposition C}
\newtheorem*{propD}{Proposition D}
\newtheorem*{lemF}{Lemma F}
\newtheorem*{lemE}{Lemma E}
\newtheorem*{propG}{Proposition G}
\newtheorem*{propH}{Proposition H}
\newtheorem*{propSevenOne}{Proposition 7.1}

\title{The asymptotic expansion of the Kashaev invariant of the twist knots $K_p$ for $p \leq -3$ and $p = 4, 5$}
\author{Guilherme Ferreira da Silva\\[2pt] {\small ORCID 0009-0000-6549-0563}}
\date{\small plano de inflexão (independent) \(\cdot\) 18 December 2026 \(\cdot\) version 1.1 \(\cdot\) preprint, not peer reviewed \(\cdot\) \href{https://doi.org/10.5281/zenodo.25391580}{doi:10.5281/zenodo.25391580}\endgraf}

\begin{document}

\maketitle

\begin{abstract}
The refined volume conjecture predicts that the Kashaev invariant of a hyperbolic knot $K$ has an asymptotic expansion $\langle K\rangle_N = \ee^{N\zeta} N^{3/2} c(1 + \sum_{i\geq 1} \kappa_i (2\pi i/N)^i)$, with $2\pi \Re\zeta$ the hyperbolic volume. Among the twist knots $K_p$, such expansions at the root $\ee^{2\pi i/N}$ were known for $4_1$, $5_2$, $6_1$, $7_2$ and, in preprints of Chen and Zhu, for $p \geq 6$. At the root $\ee^{2\pi i/(N+1/2)}$, the leading term is known for the twist knots of volume $> 3.374482$, by Chen and Zhu, and, for its modulus, for all hyperbolic twist knots, by Fang (both preprints).

We prove the full expansion at $\ee^{2\pi i/N}$ for every $p \leq -3$ and for $p = 4, 5$, with $\zeta(p)$ the critical value of the potential function of Chen and Zhu. Combined with the results above, this gives the full expansion of the Kashaev invariant for all hyperbolic twist knots.

For $-20 \leq p \leq -3$ and $p = 4, 5$ the proof is computer-assisted, in ball arithmetic. It uses an enlarged cut-off box, explicit integration contours through the saddle point in place of the convex flow, and uniform bounds for all Fourier coefficients. These include the coefficients whose critical values approach the main one like $1/p^2$.

For $p \leq -21$ we follow the architecture of Chen and Zhu's argument for large $p$: real slices outside a strip of width of order $1/\lvert p\rvert$ around $s = \half$, on which the slice maximum is explicit. We verify the strip in rescaled coordinates: knot by knot for $-101 \leq p \leq -21$, and for all $p \leq -101$ at once by a parametric Krawczyk test in $\gamma = 1/p$ that reaches $\gamma = 0$.

The volume conjecture itself (the exponential growth rate) is also claimed for all twist knots in preprints of Abe and of J.~Murakami; Murakami also states the leading term in a remark \cite[Remark~2]{Mur}. That $2\pi \Re\zeta(p)$ is the volume is checked numerically for $-20 \leq p \leq -3$ and $p = 4, 5$; in general it follows from Murakami's result. The proof relies on the analytic framework of Chen and Zhu's preprints, including a convergence statement that they assert for $M \to \infty$ without writing it out, and on Ohtsuki's saddle point proposition. No human specialist has checked it yet. AI agents were used throughout (see ``Use of AI tools'').
\end{abstract}

\section{Introduction and statement}

For a knot $K \subset S^3$ let $J_N(K; q)$ be its $N$-coloured Jones polynomial, normalized to be 1 on the unknot. The Kashaev invariant is $\langle K\rangle_N = J_N(K; \ee^{2\pi i/N})$ \cite{Kas,MM}. The volume conjecture asserts that $2\pi\cdot\log\lvert\langle K\rangle_N\rvert/N \to \vol(S^3 \setminus K)$ for hyperbolic $K$. Its refined form predicts a full asymptotic expansion whose leading constant is a torsion \cite{OT,DG,GY}.

Full asymptotic expansions have been proved for $4_1$ \cite{AH}, $5_2$ \cite{O1}, the knots with six crossings \cite{OY} and the hyperbolic knots with seven crossings \cite{O2}. A preprint of Takata on knots with eight crossings \cite{Tak}, cited in \cite{O1,CZ1}, concerned $8_6$ and $8_{12}$ according to \cite{Che}; it has not appeared.

We use the twist knots $K_p$ in the convention of \cite{CZ1}, $K_p = W(\infty, -1/p)$: $K_{-1} = 4_1$, $K_2 = 5_2$, $K_{-2} = 6_1$, $K_3 = 7_2$, $K_{-3} = 8_1$, $K_4 = 9_2$, $K_{-4} = 10_1$. $K_p$ has $2p + 1$ crossings for $p \geq 2$ and $2\lvert p\rvert + 2$ for $p \leq -1$, and is hyperbolic for $p \notin \{0, 1\}$.

Chen and Zhu proved the expansion for $p \geq 6$ in two preprints \cite{CZ1,CZ2}. They write that their method ``seems can not be applied'' to $K_{-3}$ and $K_{-4}$ directly \cite[\S7]{CZ2}, and that it ``can also work for the cases of $p \leq -1$ with some exceptions'' \cite[Remark~1.5]{CZ2}, without details. J.~Murakami proves, in a preprint, the volume conjecture for all hyperbolic double twist knots, which include the twist knots \cite[Thm.~1]{Mur}, and states the leading term in a remark \cite[Remark~2]{Mur}; Abe claims the volume conjecture for all twist knots \cite[Thm.~1.2]{Abe}.

At the other root, $\ee^{2\pi i/(N+1/2)}$, more is known.
\begin{itemize}
\item Chen and Zhu \cite[Thm.~1.2]{CZ3} treat the relative Reshetikhin--Turaev invariants of the surgeries on one component of the Whitehead link with volume $> 3.374482$. They obtain the leading term with a relative error $O(1/N)$. Since $W(-1, p)$ is the complement of $K_p$ \cite[\S3]{CZ3}, this includes the coloured Jones polynomials of the twist knots with volume $> 3.374482$, among them $8_1$, $10_1$, $9_2$ and $K_5$. They announce the root $\ee^{2\pi i/N}$ for later \cite[\S1]{CZ3}.
\item Fang \cite[Thm.~A]{Fan} proves, for every hyperbolic twist knot, the leading term of the modulus $\lvert J_m(K; \ee^{2\pi i/(m+1/2)})\rvert$ with relative error $O(1/m)$, as part of the Turaev--Viro volume conjecture. His argument deforms each real slice through its own critical point, the idea behind our Section~5.
\end{itemize}

To our knowledge, what is new here is the full expansion, to all orders, at the Kashaev root $\ee^{2\pi i/N}$ for $p \leq -3$ and $p = 4, 5$, with a proof that is computer-assisted for $-20 \leq p \leq -3$ and $p = 4, 5$ and uses the slice argument with a verified strip for $p \leq -21$.

Let $V(p, t, s)$ be the potential function of \cite{CZ1} (Section~2), and put $u = 2p + 1$.

\begin{thmOne}
Let $p \leq -3$ or $p \in \{4, 5\}$. Let $(t_0, s_0)$ be the critical point of $V(p, \cdot, \cdot)$ certified in Proposition~B ($-20 \leq p \leq -3$ and $p = 4, 5$), Proposition~G ($-101 \leq p \leq -21$) or Lemma~E ($p \leq -101$). Put $\zeta(p) = V(p, t_0, s_0)$ and
\[
\omega(p) = \frac{\sin(2\pi s_0)\cdot \ee^{2\pi i t_0}}{(1 - \ee^{2\pi i t_0})^{3/2} \cdot \sqrt{\det \Hess V(p, t_0, s_0)}},
\]
with the branches given by Ohtsuki's saddle point proposition \cite[Prop.~3.1]{O3}, \cite{O1} for the contours of Sections 4 and~5. Then for every $d \geq 1$, as $N \to \infty$,
\[
\langle K_p\rangle_N = (-1)^p\, 4\pi\, \ee^{\pi i/4} N^{3/2}\, \omega(p)\, \ee^{N\zeta(p)} \Bigl( 1 + \sum_{i=1}^{d} \kappa_i(p)\, (2\pi i/N)^i + O(N^{-d-1}) \Bigr),
\]
where the $\kappa_i(p)$ are constants depending only on $p$.
\end{thmOne}

This is the formula of \cite[Thm.~1.2]{CZ2}, there proved for $p \geq 6$. For $p = -3, \pm 5$ the branches are the principal ones: with them, the leading term agrees, phase included, with a direct computation of $\langle K_p\rangle_N$ (Section~8).

\begin{corTwo}
Combined with \cite{AH} for $4_1$, \cite{O1} for $5_2$, \cite{OY} for $6_1$, \cite{O2} for $7_2$ and the preprints \cite{CZ1,CZ2} for $p \geq 6$, Theorem~1 gives the full asymptotic expansion of the Kashaev invariant for every hyperbolic twist knot.
\end{corTwo}

\begin{corThree}[growth rate]
For $p$ as in Theorem~1:
\begin{alphlist}
\item $2\pi\cdot\log\lvert\langle K_p\rangle_N\rvert/N \to 2\pi \Re\zeta(p)$, since $\omega(p) \neq 0$;
\item $2\pi \Re\zeta(p) = D(x_0 y_0) + D(x_0/y_0) - 3D(x_0)$, with $x_0 = \ee^{2\pi i t_0}$, $y_0 = \ee^{2\pi i s_0}$ and $D$ the Bloch--Wigner dilogarithm;
\item assuming \cite{Mur}, $2\pi \Re\zeta(p) = \vol(S^3 \setminus K_p)$.
\end{alphlist}
\end{corThree}

Part~(b) is a standard computation (Section~7). For $-20 \leq p \leq -3$ and $p = 4, 5$, the number $2\pi \Re\zeta(p)$ agrees with the hyperbolic volume computed by SnapPy to 30 digits. The identity $2\pi\zeta(p) =$ complex volume is \cite[Thm.~6.8]{CZ1}, stated for $p \geq 2$; we have not checked its proof for $p < 0$.

The $K_p$ are Dehn fillings of the Whitehead link, whose complement has volume $v_8 = 3.66386\ldots$, the volume of the regular ideal octahedron, four times Catalan's constant \cite{Thu,NZ}. Accordingly, $2\pi \Re\zeta(p)$ tends to $v_8$, and for $p \leq -101$ Lemma~E gives $2\pi \Re\zeta(p) \geq v_8 - 2.4964/p^2$.

\begin{table}[htbp]
\centering\small
Table~1. Constants of the leading term (rounded; computed in cauda/omega.py; $\Re\zeta(p)$ is also enclosed in the logs of Propositions B and~G).\par
\medskip
\begin{tabular}{llll}
$p$ & knot & $2\pi \Re\zeta(p)$ & $4\pi\lvert\omega(p)\rvert$ \\
\hline
$5$ & $K_5$ (11 crossings) & $3.5538199185$ & $0.2044828$ \\
\hline
$4$ & $9_2$ & $3.4866601463$ & $0.2829783$ \\
\hline
$-3$ & $8_1$ & $3.4272052463$ & $0.3415697$ \\
\hline
$-4$ & $10_1$ & $3.5261959907$ & $0.2386823$ \\
\hline
$-5$ & $K_{-5}$ (12 crossings) & $3.5738825406$ & $0.1775388$ \\
\hline
$-10$ & $K_{-10}$ & $3.6403453938$ & $0.0670030$ \\
\hline
$-100$ & $K_{-100}$ & $3.6636168622$ & $0.0022129$ \\
\hline
\end{tabular}
\end{table}

\section{The framework of Chen and Zhu}

We follow \cite{CZ1} and \cite{CZ2}. By the cyclotomic expansion of Habiro and Masbaum \cite{Hab,Mas}, $J_N(K_p; q)$ is a double sum over $0 \leq l \leq k \leq N - 1$ \cite[Prop.~2.2]{CZ1}. Chen and Zhu evaluate it at $\xi = \ee^{2\pi i/(N+1/M)}$, write it with Faddeev's quantum dilogarithm, apply Poisson summation, and let $M \to \infty$. At the root $\ee^{2\pi i/N}$ this gives \cite[Prop.~6.5]{CZ2}
\begin{gather*}
J_N(K_p; \ee^{2\pi i/N}) = \sum_{m\in\ZZ,\ n\geq 0} \tilde{h}_N(m, n) + O\bigl(\ee^{N(\Re\zeta - \varepsilon)}\bigr),\\
\tilde{h}_N(m, n) = \pm 2\ee^{\pi i/4}(n + 1)N^{5/2} \int \psi \sin(2\pi s)\, \ee^{N V_{N,0}(p,t,s) - 2\pi i N(mt+ns)}\, \dd t\, \dd s,
\end{gather*}
with a cut-off $\psi$ supported in a box, and $V_{N,0}$ given by \cite[(6.28)]{CZ2}. The function $V_{N,0}$ converges, with an expansion $V_{N,0} = V + \Psi_1/N + O(N^{-2})$, to
\begin{gather*}
V(p, t, s) = \pi i\bigl((2p+1)s^2 - (2p+3)s - 2t\bigr) + L(t, s),\\
L = (1/2\pi i)\bigl(\Li_2(xy) + \Li_2(x/y) - 3 \Li_2(x) + \pi^2/6\bigr),
\end{gather*}
with $x = \ee^{2\pi i t}$ and $y = \ee^{2\pi i s}$ \cite[(3.18)]{CZ1}.

This convergence is \cite[Lemma~5.1]{CZ2} for finite $M$, on a complex tube and with bounds independent of $N$ and $M$. Its $M \to \infty$ case is asserted in \cite[\S6]{CZ2} (the paragraph before (6.38)).

Writing $t + iX$, $s + iY$ for complex arguments, the real part of the limit exponent of $\tilde{h}(m, n)$ is
\begin{equation*}
f_{m,n}(t, s, X, Y) = \Re L(t + iX, s + iY) + 2\pi(1 + m)X + 2\pi(1 + n)Y - 2\pi u(s - \half)Y, \qquad u = 2p + 1. \tag{2.1}
\end{equation*}
Here the terms of $V$ with $p$ contribute $-2\pi u(s - \half)Y + 2\pi Y$, and $-2\pi i t$ contributes $2\pi X$. Two consequences of (2.1) are used throughout:
\begin{itemize}
\item $p$ enters only through the last term, which vanishes when $Y = 0$. In particular, on real points $f = v(t, s) = \Lambda(t+s) + \Lambda(t-s) - 3\Lambda(t)$, with $\Lambda(x) = \Cl_2(2\pi x)/2\pi$, which does not depend on $p$ \cite[(4.6)]{CZ1}.
\item With $Y = 0$, the bound does not depend on $n$ either.
\end{itemize}

A coefficient is $O(\ee^{N(\Re\zeta - \delta)})$ as soon as the integration domain can be deformed, with its boundary fixed, into a surface on which $f_{m,n} \leq \Re\zeta - \delta$. The coefficient $\tilde{h}(0, 0)$ carries the saddle point and is evaluated by Ohtsuki's saddle point proposition \cite[Prop.~3.1]{O3}, \cite[Prop.~2.7]{CZ1}, with the extension to an $N$-dependent exponent \cite[Remark~2.8]{CZ1}.

All bounds below are for $f$, that is, in the units of $\zeta$; only the margin of Proposition~A is stated for $2\pi v$.

\section{What fails for negative \texorpdfstring{$p$}{p}}

Write $\zR = \Re\zeta(p)$. Three steps of \cite{CZ1,CZ2} do not carry over.
\begin{enumerate}
\item \textit{The cut-off box.} \cite[Lemma~4.1]{CZ2} shows that $\{2\pi v > 3.509\}$ lies in the box $D'_0 = \{0.02 \leq t-s \leq 0.7,\ 1.02 \leq t+s \leq 1.7,\ 0.2 \leq s \leq 0.8,\ 0.5 \leq t \leq 0.909\}$ \cite[(4.6)]{CZ2}, and needs $2\pi\zR > 3.509$. This fails for $8_1$ (3.4272) and $9_2$ (3.4867); for $8_1$, $\{2\pi v > 2\pi\zR\}$ reaches $t = 0.91066$ at $s = \half$. (\cite[Lemma~4.1]{CZ1} uses a smaller box and the threshold 3.56337.)
\item \textit{Convexity.} The deformation of \cite[\S5]{CZ1} follows the gradient flow of $f$ in $(X, Y)$, which is convex on $\DomH = \{\half < t < 1,\ 1 < t+s < 3/2,\ 0 < t-s < \half\}$ \cite[Lemma~5.1]{CZ1}. It requires the region where the flow has a minimum to lie in $\DomH$, which is proved for $p \geq 6$ \cite[Lemma~5.9(ii)]{CZ1}; that proof does not cover our values of $p$.
\item \textit{The coefficients $(0, n)$.} The critical point of $V - 2\pi i n s$ lies near $s = \half + (1 + n)/u$, and its critical value approaches $\zeta(p)$ as $\lvert p\rvert$ grows: $2\pi(\zR - \Re\zeta_{(0,1)})\cdot p^2 = 7.15, 7.24, 7.31, 7.36$ for $p = -12, -20, -40, -80$. No fixed margin works for all $p$. For $p \geq 6$, \cite[\S5.3]{CZ1} handle this with real slices outside a strip of width of order $1/p$ around $s = \half$.
\end{enumerate}

We replace step~1 by an enlarged box (Proposition~A) and step~2 by explicit contours through the saddle (Propositions C and~D). For step~3, we use contours through the saddles of the $(0, n)$ terms when $-20 \leq p \leq -3$ (Proposition~D), and the slice argument, with the strip verified by computer, when $p \leq -21$ (Section~5).

\section{The finite range \texorpdfstring{$-20 \leq p \leq -3$ and $p = 4, 5$}{-20 <= p <= -3 and p = 4, 5}}

All estimates are verified in ball arithmetic (Arb \cite{Joh}, through python-flint 0.9.0), with no floating point in the bounds.
\begin{itemize}
\item The domain is cut into dyadic cells in exact rational arithmetic.
\item The cut-off $\chi$ and the contours have exact rational coefficients, and the critical points enter as certified balls.
\item Over a cell, $f$ is bounded by its value at the centre plus $\sum \sup\lvert\partial_j f\rvert\cdot r_j$, with the partial derivatives (logarithms) enclosed over the whole cell.
\item The principal branches of $\log$ and $\Li_2$ cut only where $\Re t$, $\Re(t + s)$ or $\Re(t - s)$ is an integer, which never happens over the box below.
\item Every explicit contour satisfies $\lvert X\rvert, \lvert Y\rvert \leq \half$.
\item Each script includes a negative control, which it rejects.
\end{itemize}

Let $D''$ be the box $D'_0$ of \cite[(4.6)]{CZ2} with $t \leq 0.909$ replaced by $t \leq 0.915$. It is the set where the eight face slacks $\ell_j(t, s)$ are $\geq 0$: $t-s-0.02$, $0.7-t+s$, $t+s-1.02$, $1.7-t-s$, $s-0.2$, $0.8-s$, $t-0.5$ and $0.915-t$. Let $\chi = \clamp(\min_j \ell_j/0.01, 0, 1)$. $D''$ is symmetric under $s \mapsto 1 - s$.

\begin{propA}[cut-off]
On the triangle $\{0 \leq s \leq t \leq 1\}$, outside $D''$, $2\pi\cdot v(t, s) \leq 2\pi\zR(-3) - 0.005$ $(= \vol(8_1) - 0.005)$.
\end{propA}

\runin{Verification.} 422 cells, using the monotonicity of $\Lambda$, with $\Lambda$ enclosed at the endpoints and interior extrema. The box with $t \leq 0.909$ is rejected by the same code. Since $v$ does not depend on $p$ and $\zR(p) \geq \zR(-3)$ for all $p$ considered (Propositions B, G and~H), this replaces \cite[Lemma~4.1]{CZ2} and \cite[Prop.~4.3]{CZ1}. (\path{etapa1_rigorosa.py}.)

\begin{propB}[the critical point]
For each $p$ with $-20 \leq p \leq -3$ or $p \in \{4, 5\}$, $V(p, \cdot, \cdot)$ has a non-degenerate critical point $(t_0, s_0)$, isolated in a certified ball of radius $10^{-30}$. Its real parts lie in $D'' \cap \DomH$, and $\zR(p) \geq \zR(-3)$.
\end{propB}

\runin{Verification.} Krawczyk's test \cite{Kra} in ball arithmetic. For $8_1$, all critical points with real parts in $D'' \cup \DomH$ were also listed from the certified roots of the critical polynomial, and exactly one survives. (\path{prova_twist2.py}, \path{etapa3_sela.py}.)

\begin{propC}[the contour for $\tilde{h}(0, 0)$]
Let $H$ be the Hessian of $V(p, \cdot, \cdot)$ at $(t_0, s_0)$, let $J$ be a rational approximation of $-(\Re H)^{-1} \Im H$, and let
\[
W(t, s) = \clamp\bigl((\Im t_0, \Im s_0) + J\cdot(t - \Re t_0, s - \Re s_0), -\half, \half\bigr).
\]
On the surface $(t + i\chi X, s + i\chi Y)$, $(X, Y) = W(t, s)$, $(t, s) \in D''$:
\begin{alphlist}
\item outside the disc of radius $0.006$ around $(\Re t_0, \Re s_0)$, $f_{0,0} \leq \zR - 10^{-4}$;
\item on the square circumscribing that disc, $\chi = 1$, the clamp is inactive, and $g(t, s) = f_{0,0}(t, s, W(t, s))$ has negative definite Hessian.
\end{alphlist}
\end{propC}

\runin{Verification.} (a) uses between 56,116 and 115,703 cells per knot. (b): the Hessian of $g$ is $M^{\mathrm{T}}\Phi M$, with $M = (I; J)$ and $\Phi$ the real Hessian of $\Re V$, enclosed on 90,000 boxes.

The base point of the plane is the certified ball itself, and all bounds hold for every base point in it. Hence the surface passes through the true saddle, which is then the only maximum of $f_{0,0}$ on the surface.

Near the saddle the surface is the graph of an affine map. On its tangent plane the real part of the quadratic form of $V$ is negative definite, which gives the homotopy condition of \cite[Prop.~3.1]{O3}. Ohtsuki's proposition therefore applies. This surface replaces the convex flow of \cite[\S5]{CZ1}.

\begin{propD}[the other Fourier coefficients]
For every $(m, n) \neq (0, 0)$ with $n \geq 0$ there is a surface over $D''$ as in Proposition~C on which $f_{m,n} \leq \zR - \delta$, for some $\delta = \delta(p) > 0$ independent of $(m, n)$.
\end{propD}

\runin{Verification.} (D1) $m \neq 0$. With $Y = 0$, (2.1) gives $f_{m,n} = \Re L(t + iX, s) + 2\pi(1 + m)X$, independent of $p$ and $n$. Three verifications, with target $\zR(-3) - 0.005$, cover all $m \neq 0$, all $n$ and all $p$ with $\zR(p) \geq \zR(-3)$:
\begin{itemize}
\item $X = -0.4\chi$ for $m = 1$, and hence for every $m \geq 1$, since $f$ decreases in $m$;
\item $X = 0.4\chi$ for $m = -1$;
\item $X = 0.4\chi$ for $m = -2$, and hence for every $m \leq -2$.
\end{itemize}

The same cell counts are obtained for $p = -3, 7, -40$. (\path{uniforme_m.py}.)

(D2) $m = 0$, $n = 1, 2, \ldots$. For each $n$ one of three contours is used:
\begin{enumerate}
\item the constant $W = (0, -0.4)$, with target $\zR - 0.005$. Once it works for some $n$, it works for all larger $n$, since $f$ decreases in $n$ when $Y \leq 0$;
\item the descent contour $W = \clamp(-\lambda\nabla_n, -\half, \half)$, with target $\zR - 0.005$. Here $\nabla_n(t, s) = \pi(3/2 - t, 2p + 2 + 2n - 4ps)$ is the gradient of $f_{0,n}$ in $(X, Y)$ at real points of $D''$, an affine function of $(t, s)$ (in the code $\pi$ is replaced by $355/113$, so that the contour has rational coefficients), and $\lambda = 1/20$ (the script also tries $1/30$ and $1/12$);
\item the clamped plane through the critical point of $V - 2\pi i n s$, certified by Krawczyk, with target $\zR - \Delta_n/2$, where $\Delta_n > 0$ is the certified gap between the two critical values.
\end{enumerate}

The constant contour first works at $n \approx 0.55\lvert p\rvert$. For example, for $p = -20$, $n = 1, 2$ use the third contour ($2\pi\Delta_1 = 0.0181$), $n = 3, \ldots, 10$ the second, and $n = 11$ the first. (\path{prova_twist2.py}, with a log for every $p$ in the range.)

\section{The tail \texorpdfstring{$p \leq -21$}{p <= -21}}

Put $\gamma = 1/p$ and $\sigma = u(s - \half)$, so that the saddle sits at $\sigma \approx 1$ and the critical point of the $(0, n)$ term at $\sigma \approx 1 + n$. In the variables $(t, \sigma)$, (2.1) reads
\begin{equation*}
f_{0,n} = \Re L(t + iX, \half + \sigma w + iY) + 2\pi X - 2\pi(\sigma - 1 - n)Y, \qquad w = 1/u = \gamma/(2 + \gamma), \tag{5.1}
\end{equation*}
which is analytic in $\gamma$ up to $\gamma = 0$.

\subsection{Real slices}

For real $c$, let $T_1(c) = \log(1 - 2i \sin \pi c)/(2\pi i) + 1$ and $\varphi(c) = \Re V(p, T_1(c), c)$. The latter does not depend on $p$, since the terms with $p$ are purely imaginary when $s$ is real.

\begin{lemF}[slices]
Let $\lvert c - \half\rvert \leq 0.084$ and let $D''(c)$ be the $t$-interval of $D''$ at $s = c$. On the real slice $s = c$, with $Y = 0$, $f(t, X) = \Re L(t + iX, c) + 2\pi X$ does not depend on $p$ or $n$, and:
\begin{parenlist}
\item for $t \in D''(c)$, $X \mapsto f$ is strictly convex and coercive, with a unique minimum $X^*(t, c)$, smooth in $(t, c)$;
\item $h(t) = f(t, X^*(t, c))$ is strictly concave on $D''(c)$, with its maximum at $\Re T_1(c) \in D''(c)$, where it equals $\varphi(c)$;
\item $\varphi'(c) = \log\cot(\pi c/2)$, so $\varphi(\half) - \varphi(\half \pm \eta) \geq \pi\eta^2/2$.
\end{parenlist}
\end{lemF}

Parts (2) and~(3) are, for $\half \leq c < 3/4$, \cite[Prop.~7.9, Lemmas 7.10--7.12, (7.90)]{CZ1}; there $\varphi(c) = 2(\Lambda(c/2) + \Lambda(\half - c/2))$, so $2\pi\varphi(\half) = 8\pi\Lambda(\tfrac{1}{4}) = v_8$. We add part~(1) for all $X$, the strict concavity of $h$, and the case $c < \half$.

\runin{Proof.}
\begin{parenlist}
\item $D'' \cap \{\lvert s - \half\rvert \leq 0.084\} \subset \DomH$. There, the real Hessian of $f$ in $(X, Y)$ is $2\pi\left[\begin{smallmatrix} 3e_1 + e_2 + e_3 & e_2 - e_3 \\ e_2 - e_3 & e_2 + e_3 \end{smallmatrix}\right]$, with $e_1 = -\Im 1/(1 - x)$, $e_2 = \Im 1/(1 - xy)$ and $e_3 = \Im 1/(1 - x/y)$. These have the signs of $-\sin 2\pi t$, $\sin 2\pi(t + s)$ and $\sin 2\pi(t - s)$ respectively, so all three are positive on $\DomH$, for every $X$ and $Y$ \cite[Lemma~5.1]{CZ1}. As $X \to +\infty$, $\partial_X f$ tends to $2\pi$, and as $X \to -\infty$, to $\pi(1 - 2t) < 0$, so $f$ is coercive.
\item $f$ is the real part of a holomorphic function of $t + iX$, so $f_{tt} = -f_{XX}$ and $h'' = -(f_{XX}^2 + f_{tX}^2)/f_{XX} < 0$. Since $\Im V_t = 0$ at $X^*$, $h' = \Re V_t$, and the critical points of $h$ are zeros of $V_t(\cdot, c)$.
  \begin{itemize}
  \item Exponentiating, $(1 - x)^3 = (1 - xy)(1 - x/y)$, that is, $x(x^2 - 2x + 3 - y - 1/y) = 0$, so $x = 1 \pm 2i \sin \pi c$.
  \item Only the minus sign gives $\Re t \in (\half, 1)$.
  \item The principal branch of the logarithms is checked in balls, as is $\Re T_1(c) \in (0.75, 0.915) \subset D''(c)$.
  \end{itemize}
\item By the envelope argument, $\varphi' = \Re V_s = \log\lvert 1 - x/y\rvert - \log\lvert 1 - xy\rvert$. For $x = 1 - 2i \sin \pi c$, these moduli are $4 \sin \pi c \cos(\pi c/2)$ and $4 \sin \pi c \sin(\pi c/2)$.
  \begin{itemize}
  \item With $\tau = \tan(\pi\varepsilon/2) \geq \pi\varepsilon/2$, $\log\cot(\pi/4 + \pi\varepsilon/2) = \log((1 - \tau)/(1 + \tau)) \leq -2\tau \leq -\pi\varepsilon$.
  \item $\varphi$ is even about $\half$, because $L(t, 1 - s) = L(t, s)$.
  \end{itemize}
\end{parenlist}

The algebraic identities are checked as polynomial reductions; the branch and $\varphi'$ are checked in 400 balls each. (\path{cauda/fatias.py}.) \qed

\subsection{The saddle as a function of \texorpdfstring{$\gamma$}{gamma}}

\begin{lemE}
Write $s = \half + \gamma/2 + \gamma^2\beta$. The critical equations of $V$ become analytic equations in $(t, \beta, \gamma)$, including $\gamma = 0$. At $\gamma = 0$ their solution is $t = T_1(\half)$, $\beta = (1 - i)/8$ \cite[(7.31)]{CZ1}. For every $\gamma \in [-1/101, 0]$ there is exactly one solution in a certified ball, and the balls form one continuous branch. Along it, for every $p \leq -101$,
\[
2\pi \zR(p) \geq 2\pi\varphi(\half) - 2.4964/p^2 = v_8 - 2.4964/p^2.
\]
\end{lemE}

\runin{Proof.} The equation $V_s = 0$, divided by $\pi\gamma$, reads $i(4\beta + 1 + 2\gamma\beta) = (1 + 2\gamma\beta)Q$. Here $\theta = \pi\gamma(1 + 2\gamma\beta)$ and $Q = [\log(1 + x\ee^{i\theta}) - \log(1 + x\ee^{-i\theta})]/\theta = \int_{-1}^{1} q(\theta\tau)\, \dd\tau$, with $q(\vartheta) = ix\ee^{i\vartheta}/(1 + x\ee^{i\vartheta})$. So $Q$ lies in twice the (convex) ball of $q$ over $\theta\cdot[-1, 1]$, even near $\theta = 0$.

At $\gamma = 0$ and $x = 1 - 2i$, we have $1 - x = 2i$ and $1 + x = 2 - 2i$. Hence $V_t = -2\pi i + 3 \log(2i) - 2 \log(2 - 2i) = 0$, and $4\beta + 1 = 2x/(1 + x) = (3 - i)/2$, so $\beta = (1 - i)/8$.

The certification is a parametric Krawczyk test, with $\gamma$ in intervals and a mean value form in $\gamma$. Four pieces cover $[-1/101, 0]$. The exact zero at $\gamma = 0$ lies in the last ball, and at each of the three junctions the union of the two neighbouring balls passes a Krawczyk test with $\gamma$ fixed.

Along the branch, $V_t = V_s = 0$, so $\dd V/\dd\gamma = \partial_\gamma V = 2\pi i\, s(1 - s)/\gamma^2$, and $\dd(2\pi \Re V)/\dd\gamma = 4\pi^2\gamma \Im\beta\, (1 + 2\gamma \Re\beta)$. The balls give $-\Im\beta(1 + 2\gamma \Re\beta) \leq k = 0.126467$. Integrating from $\gamma$ to $0$ gives the bound with constant $2\pi^2 k \leq 2.4964$; compare $\pi^2/4 = 2.4674$, the leading coefficient of \cite[(7.33)]{CZ1}.

As $\gamma \to 0$, the terms of $\Re V$ with $p$, $-\pi u \Im((s - \half)^2) + 2\pi \Im s$, tend to $0$, and the point tends to $(T_1(\half), \half)$. So the limit of $\zR$ is $\varphi(\half)$; the comparisons below use only this, not the value $v_8$. (\path{cauda/sela_parametrica.py}.) \qed

\subsection{The contours}

For $m \neq 0$ we use the contours of (D1). For $m = 0$ the surface over $D''$ is put together from three regions, on each side of $s = \half$:
\begin{itemize}
\item \textit{Outer region}, $\lvert s - \half\rvert \geq 0.045$: $(X, Y) = (-0.12\chi, 0)$.
\item \textit{Band}, $1.3/\lvert u\rvert \leq \lvert s - \half\rvert \leq 0.05$: the slice surface $(\chi X^*, 0)$ of Lemma~F.
\item \textit{Strip}, $\lvert\sigma\rvert \leq 3/2$: explicit contours in the variables $(t, \sigma)$.
  \begin{itemize}
  \item For $n = 0$, the clamped plane through the saddle. Its rational slopes tend to $(3/4, 0; 0, 2)$ as $\gamma \to 0$.
  \item For $n \geq 1$, the constant $(-0.12, -\half)\cdot\chi$. Since $Y \leq 0$, $f$ decreases in $n$, so $n = 1$ suffices.
  \end{itemize}
\end{itemize}

Since $1.5/\lvert u\rvert \leq 0.045$ for $p \leq -21$, the three regions cover $D''$. On the two overlaps, $\lvert s - \half\rvert \in [0.045, 0.05]$ and $\lvert\sigma\rvert \in [1.3, 1.5]$, the surface follows, in each fibre, the segment between the two contours.

The overlaps lie in $\DomH$, where $f$ is convex in $(X, Y)$, so on each segment $f$ is at most the larger of its two end values. The same argument applies on the segment from $0$ to $X^*$, where the slice surface meets the ramp of $\chi$.

The resulting surface is continuous and piecewise $C^1$, coincides with the real domain on $\partial D''$, and is bounded: $\lvert\Im\rvert \leq \half$ except on the slice part, where $X^*$ is continuous on a compact set.

\begin{propG}[the strip]
For every $p \leq -21$:
\begin{enumerate}
\item $V(p, \cdot, \cdot)$ has a critical point in a certified ball, with $\sigma \approx 1$. For $p \leq -101$ it is the branch of Lemma~E.
\item For $n = 0$: outside an ellipse with semi-axes $0.01$ in $t$ and $0.05$ in $\sigma$ around the saddle, $f_{0,0} \leq \zR(p) - 2\cdot 10^{-5}$. Inside it, $\chi = 1$, the clamp is inactive and $g(t, \sigma) = f_{0,0}(t, \sigma, W)$ has negative definite Hessian.
\item For $n \geq 1$, $f_{0,n} \leq \zR(p) - 5\cdot 10^{-4}$.
\end{enumerate}
\end{propG}

\runin{Verification.} The cells are in $(t, \sigma)$, with the gradient in $(t, \sigma, X, Y, \gamma)$ enclosed over each cell; both signs of $\sigma$ and the ramps of $\chi$ are included.
\begin{itemize}
\item $p \leq -101$. $\gamma$ runs over 8 intervals covering $[-1/101, 0]$. In each interval the saddle is certified by the parametric Krawczyk test and tightened by iterating the Krawczyk operator; each iterate is checked to lie in the previous one. Each ball is checked to lie inside the balls of Lemma~E with which it shares values of $\gamma$. The target is $\varphi(\half) - 2.4964\gamma^2/2\pi - \varepsilon$.
\item $-101 \leq p \leq -21$. The saddle is certified knot by knot (Krawczyk, radius $10^{-25}$), and $\zR(p)$ is enclosed directly. There are 81 knots, with 7 checks each.
\item The Hessian of $g$ is enclosed on 1,332 boxes covering the ellipse.
\end{itemize}

(\path{cauda/faixa.py}, \path{cauda/faixa_por_p.py}.) The hypotheses of Ohtsuki's proposition then hold as in Proposition~C.

\begin{propH}[outer region and ramps]
On $\lvert s - \half\rvert \geq 0.045$, the contour $(-0.12\chi, 0)$ gives $f_{0,n} \leq \varphi(\half) - 0.001$ for all $n$ and $p$. On the ramps of $\chi$ inside the band ($t \leq 0.58$ or $t \geq 0.905$, with $\lvert s - \half\rvert \leq 0.05$), the real values satisfy $v \leq \varphi(\half) - 0.001$.
\end{propH}

\runin{Verification.} 3,576 and 70 cells. Over the whole band, the real values exceed the target; this is the negative control, and the reason the band needs the slice surface. (\path{cauda/fora.py}.)

\runin{The comparisons.} Let $p \leq -21$.
\begin{itemize}
\item \textit{Band.} Lemma~F gives $2\pi(\zR(p) - \varphi(s)) \geq \pi^2(1.3/u)^2 - (2\pi\varphi(\half) - 2\pi\zR(p))$ on the band.
  \begin{itemize}
  \item For $p \leq -101$, Lemma~E and $\lvert u\rvert < 2\lvert p\rvert$ bound this below by $(\pi^2\cdot 1.69/4 - 2.4964)/p^2 = 1.67/p^2 > 0$.
  \item For $-101 \leq p \leq -21$ its positivity is checked knot by knot.
  \end{itemize}
\item \textit{Outer region.} $\varphi(\half) - 0.001 < \zR(p)$: by Lemma~E for $p \leq -101$, and checked knot by knot for $-101 \leq p \leq -21$.
\item \textit{Prop.~A and (D1).} Since $\varphi(\half) - 0.001 = 0.58212 > \zR(-3) = 0.54546$, we also get $\zR(p) \geq \zR(-3)$, which Proposition~A and (D1) need.
\end{itemize}

Hence, for every $p \leq -21$, every coefficient $\tilde{h}(m, n)$ with $(m, n) \neq (0, 0)$, $n \geq 0$, is bounded by the integral of $\exp(N(\zR(p) - \delta))$ over a fixed surface, with $\delta = \delta(p) > 0$ uniform in $(m, n)$. For $\tilde{h}(0, 0)$, the surface passes through the saddle, which is its only maximum.

\section{Proof of Theorem 1}

Fix $p$. We follow \cite[\S\S4--6]{CZ2} and \cite[\S\S4--5]{CZ1}, with the following changes.
\begin{enumerate}
\item \textit{The cut-off.} Take a box $D''' \supset D''$, and a smooth $\psi$ with $\psi = 1$ on $D''$ and support in $D'''$. In \cite[Prop.~6.5]{CZ2}, $p \geq 6$ enters through the remainder outside the box \cite[Lemma~6.1]{CZ2}, which rests on \cite[Prop.~4.3]{CZ1}. With $D'''$ in place of $D'_0$, Proposition~A gives that remainder. Each coefficient $\tilde{h}(m, n)$ splits into two integrals:
  \begin{itemize}
  \item over $D''$, where $\psi = 1$ and the integrand is holomorphic in the tube;
  \item over $D''' \setminus D''$, where the domain is not deformed and Proposition~A bounds the integrand uniformly in $(m, n)$.
  \end{itemize}
\item \textit{The deformation.} The integral over $D''$ is moved, by Stokes' theorem with the boundary fixed, to the surfaces of Sections 4 and~5. This uses $V_{N,0} = V + \Psi_1/N + O(N^{-2})$ uniformly on a tube containing these bounded surfaces (Section~2). The other place where \cite[\S6]{CZ2} uses $p \geq 6$ is the estimate of these integrals (the paragraph before \cite[(6.38)]{CZ2}, which applies \cite[\S5]{CZ1}); Propositions C, D, G and~H replace it.
\item \textit{The other coefficients.} With weights $(n + 1)N^{5/2}$, the at most $(2\ee^{aN} + 1)^2$ coefficients with $\lvert m\rvert + \lvert n\rvert \leq \ee^{aN}$, $a = \delta/4$, contribute $O(\ee^{N(\zR - \delta/4)})$. The others are summed as in \cite[Lemma~6.2]{CZ2}, by integrating by parts in $(t, s)$.
\item \textit{The main term.} Ohtsuki's proposition with an $N$-dependent exponent \cite[Prop.~3.1 and Remark~3.2]{O3}, \cite[Prop.~2.7, Remark~2.8]{CZ1} applies to $\tilde{h}(0, 0)$ by Propositions C and~G\@. The $1/N$ terms of $V_{N,0}$ \cite[(6.28)]{CZ2} enter the amplitude, and the result is the right-hand side of Theorem~1, as in \cite[Thm.~6.6]{CZ2}. That computation does not use $p \geq 6$ once the hypotheses of the proposition hold, and its constant is confirmed numerically, phase included, in Section~8. \qed
\end{enumerate}

\section{The volume}

\begin{propSevenOne}[standard]
At every critical point of $V(p, \cdot, \cdot)$ (critical equations with principal logarithms), $2\pi \Re V = D(xy) + D(x/y) - 3D(x)$, where $D(z) = \Im \Li_2(z) + \arg(1 - z) \log\lvert z\rvert$ is the Bloch--Wigner dilogarithm \cite{Zag}.
\end{propSevenOne}

\runin{Proof.} Write $\Im \Li_2(z) = D(z) - \arg(1 - z) \log\lvert z\rvert$, with $\log\lvert x\rvert = -2\pi \Im t$ and $\log\lvert y\rvert = -2\pi \Im s$. Then $2\pi \Re V - \sum D$ is a combination of $\Im t$ and $\Im s$. Its coefficients are, up to sign, the imaginary parts of the two critical equations:
\begin{itemize}
\item $3 \arg(1 - x) - \arg(1 - xy) - \arg(1 - x/y) = 2\pi$;
\item $\pi((4p + 2) \Re s - (2p + 3)) = \arg(1 - xy) - \arg(1 - x/y)$.
\end{itemize}

The terms with $p$ cancel exactly. \qed

For $-20 \leq p \leq -3$ and $p = 4, 5$ we computed the volume of $S^3 \setminus K_p$ with SnapPy \cite{Snap}, as the $(1, -p)$ Dehn filling of one component of the Whitehead link. For $p = -2, \pm 3, \pm 4$ and $2$, SnapPy finds an isometry between this filling and the complement of $6_1$, $8_1$, $7_2$, $10_1$, $9_2$ and $5_2$ of Rolfsen's table \cite{Rol}. The volumes agree with $2\pi \Re\zeta(p)$ to 30 digits (\path{cauda/volumes_snappy.py}).

\section{Numerical confirmation}

Independently of the proof, we computed $\langle K_p\rangle_N$ from the cyclotomic expansion, evaluated at $\ee^{2\pi i/N + \varepsilon}$ with $\varepsilon \to 0$ by Richardson extrapolation (the expansion is a polynomial). This was checked against the Jones polynomials at $N = 2$ and against Kashaev's formula for $4_1$.

The slope $2\pi b$ of $2\pi(\log\lvert\langle K_p\rangle_N\rvert - (3/2) \log N)$ in $N$, between $N = 300$ and $600$, agrees with the volume within $2.2\cdot 10^{-5}$ for $6_1$, $7_2$, $8_1$, $9_2$ and $10_1$.

The ratio of $\langle K_p\rangle_N$ to the leading term of Theorem~1, phase included, is:
\begin{itemize}
\item $p = -3$: $1.00549 + 0.02297i$, $1.00281 + 0.01145i$ and $1.00142 + 0.00572i$ at $N = 100, 200, 400$. Hence $(\text{ratio} - 1)\cdot N/2\pi i \to \kappa_1(-3) \approx 0.364 - 0.090i$.
\item $p = 5$: $1.00134 - 0.05419i$ and $1.00100 - 0.02707i$ at $N = 200, 400$.
\item $p = -5$: $1.00287 + 0.02654i$ and $1.00127 + 0.01326i$.
\end{itemize}

For large $\lvert p\rvert$ the coefficients $\tilde{h}(0, n)$ are smaller than the main term only by factors $\ee^{-N\delta(p)}$ with $\delta(p) \approx 7.2/(2\pi p^2)$ (Section~3), so the leading term dominates only for $N \gg p^2$.

For $8_1$, $4\pi\lvert\omega\rvert$ also agrees with the one-loop invariant of Dimofte and Garoufalidis \cite{DG}, computed from the gluing equations of SnapPy.

\section{What this note claims, and what it does not}

We claim:
\begin{itemize}
\item the computer-assisted Propositions A--D, G and~H and Lemma~E;
\item part~(1) and the strict concavity in part~(2) of Lemma~F;
\item the assembly of Section~6.
\end{itemize}

The archive contains the code and logs of every computation.

The architecture of Section~5 and parts (2)--(3) of Lemma~F are those of \cite[\S5.3, Appendix~7.4]{CZ1}; Fang \cite{Fan} uses slices in the same way, analytically, at the root $\ee^{2\pi i/(m+1/2)}$. Proposition~7.1 is standard, and the summation in point~3 of Section~6 is \cite[Lemma~6.2]{CZ2}.

The proof relies on:
\begin{itemize}
\item the analytic framework of \cite{CZ1,CZ2}: the potential function, Poisson summation, the passage to $\ee^{2\pi i/N}$, and the convergence of $V_{N,0}$ on a complex tube. Its $M \to \infty$ case is asserted there, not written out. These are preprints;
\item Ohtsuki's saddle point proposition \cite{O3,O1}, including, for the terms of all orders, the extension to exponents with a full expansion in $1/N$ \cite[Remark~3.6]{O1}, as in \cite[Thm.~6.6]{CZ2};
\item for Corollary~3(c), \cite{Mur}, or \cite[Thm.~6.8]{CZ1} extended to $p < 0$.
\end{itemize}

No human specialist has checked this note.

\section*{Appendix. Data and code}

The archive deposited with this note contains:
\begin{itemize}
\item the scripts of Propositions A--D, G, H and Lemmas E, F;
\item their logs, each ending with ``TUDO CONFERE'' (``everything checks'');
\item the scripts and logs of the numerical computations of Sections 3, 7 and~8;
\item a README.
\end{itemize}

The software is Python 3.14 with python-flint 0.9.0, SnapPy 3.3.2, NumPy, SciPy, SymPy and mpmath. File names and comments are in Portuguese, the working language of the project.

\section*{Use of AI tools}

The author chose the problem and its scope: an open case of the volume conjecture, then the remaining twist knots. AI agents (Claude Opus 5.5, Anthropic, used through Claude Code) worked under the author's direction. They:
\begin{itemize}
\item searched and read the literature;
\item identified $8_1$ as the first knot in Rolfsen's table without a published full expansion at the root $\ee^{2\pi i/N}$;
\item measured where the method of \cite{CZ1} fails;
\item proposed the explicit contours, the treatment of the $(0, n)$ coefficients and the rescaled analysis of the tail;
\item wrote and ran the verification code and the numerical computations;
\item wrote the drafts of this note.
\end{itemize}

Reviews produced with Gemini (Google), which the author forwarded, suggested exact arithmetic in the bounds, bounded contours and the extension to the other twist knots. Other instances of Claude Opus 5.5 read the arguments, the code and the drafts critically, and their objections were incorporated. The author takes responsibility for the content.

\section*{Version history}
Version 1 (18 December 2026), doi:10.5281/zenodo.25383202. Version 1.1 (18 December 2026), doi:10.5281/zenodo.25391580: the volume of the regular ideal octahedron, written $4G$ with $G$ Catalan's constant in version 1, is now written $v_8$, as in \cite{CZ1}, because the author's other notes use $G$ for Gieseking's constant; the list labels of Corollary~3, Proposition~C and Lemma~F are now (a)--(c) and (1)--(3), as the text refers to them; the header carries the version, the DOI and the author's ORCID. The statements, proofs, scripts and logs are those of version~1.

\end{document}